\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.12in,top=1in,bottom=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdfauthor={KeSuu},
  pdftitle={Two independent regulators in a genus-two pencil},
  pdflang={en-GB}
}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\A}{\mathcal{A}}
\newcommand{\HM}{H_{\mathcal M}}
\newcommand{\std}{\mathrm{std}}
\newcommand{\vv}{\mathbf{v}}
\newcommand{\ud}{\,\mathrm{d}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\NS}{\operatorname{NS}}
\newcommand{\Jac}{\operatorname{Jac}}
\title{\vspace{-1.7em}Two independent regulators in a genus-two pencil}
\author{KeSuu}
\date{}

\begin{document}
\maketitle

\begin{abstract}
A'Campo, Bekki and Horawa predicted that two motivic classes on their
genus-two pencil are generically independent. We prove their independence
in the rational motivic cohomology of the generic fibre over $\mathbb{Q}(t)$.
For every sufficiently large positive integer $t$, the real regulators
of these classes
are linearly independent and the Jacobian has rational Picard number one.
Writing $T=4t+1$, we show that the determinant of the regulator matrix
of A'Campo, Bekki and Horawa is asymptotic to $12\pi^3(\log T)^5/T^3$.
The leading term comes from three annuli around pairs of branch points
that coalesce at $0$, $1$ and infinity. For every integer $t$ congruent
to $3$ modulo $77$ or to $10$ modulo $21$, we also prove that the
geometric endomorphism ring of the Jacobian is $\mathbb{Z}$.
\end{abstract}

\section{Introduction and main results}
A'Campo, Bekki and Horawa \cite[\S1.9(2), p.~8]{ABH} constructed two
integral motivic classes from the marked points at $x=0$ and $x=1$ on
the genus-two pencil
\begin{equation}\label{curve}
 C_t:\quad y^2+x(x-1)y=x(x-1)\bigl(x^3+t x^2-(t+1)x+1\bigr).
\end{equation}
They expected the two classes to be generically independent. We prove
this by computing the leading term of a regulator determinant as
$t\to+\infty$. For every sufficiently large positive integer $t$, the
determinant is nonzero, so the regulators are independent. Any relation
on the generic fibre would specialise to all but finitely many of
these fibres.

For each nonsingular member of the pencil, write $C_t$ for its smooth
projective model and $J_t=\Jac(C_t)$ for its Jacobian. Write
$P_0=(0,0)$ and $P_1=(1,0)$ for the marked points and $O$ for the
point at infinity. Completing the square with $Y=2y+x(x-1)$ and
$T=4t+1$ yields
\[
 Y^2=f_T(x),\qquad
 f_T(x)=T x^2(x-1)^2+4x(x-1)(x^3-x+1).
\]
For $a=0,1$ we have $\operatorname{div}(x-a)=2(P_a-O)$. Let $\xi_a$
be the projection of the class $\alpha(P_a-O)$ of \cite[\S4]{ABH}
to the standard motive
\[
 M_t=M_{\std}(C_t)=\ker\bigl(\,\cup:\textstyle\bigwedge^2 h^1(C_t)
                \longrightarrow\Q(-1)\bigr).
\]
The projector of \cite[\S3.5, pp.~18--19]{ABH} realises this kernel
as a direct summand in the category of rational Chow motives.
We follow their untwisted weight-two convention. All motivic cohomology
groups have rational coefficients. We use \emph{integral} in Scholl's
sense of integrality over $\Z$ and write $\rho_{\Q}$ and
$\rho_{\overline{\Q}}$ for the rational and geometric Picard numbers.

For $z=u+iv$, put $\ud A=\ud u\,\mathrm d v$ and
$\vv(z)=(1,2\operatorname{Re}z,|z|^2)^{\mathsf t}$. Define
\begin{equation}\label{matrix}
 R_T=\int_{\C}\frac{\vv(z)}{|f_T(z)|}
       \begin{pmatrix}\log|z|&\log|z-1|&1\end{pmatrix}\ud A.
\end{equation}
The order of the rows and columns, the factor $2\operatorname{Re}z$
and the use of Euclidean area agree with \cite[Thm.~5.5, p.~39]{ABH}.
These conventions and the choice of $Y$ fix the leading constant below.

\begin{theorem}\label{main}
For all sufficiently large real $T$, the curve $Y^2=f_T(x)$ is nonsingular.
As $T\to+\infty$,
\begin{equation}\label{det}
 \det R_T=\frac{12\pi^3(\log T)^5}{T^3}
          \left(1+O\!\left(\frac1{\log T}\right)\right).
\end{equation}
For every sufficiently large positive integer $t$, one has
$\rho_{\Q}(J_t)=1$, and the classes $\xi_0,\xi_1$ in
$\HM^3(M_t,\Q(2))_{\Z}$ have linearly independent real regulators.
They are also linearly independent as rational motivic classes on the
generic fibre over $\Q(t)$.
\end{theorem}

\begin{theorem}\label{geometric}
If $t\in\Z$ satisfies either $t\equiv3\bmod 77$ or $t\equiv10\bmod21$,
then $C_t$ is smooth and $\End_{\overline{\Q}}(J_t)=\Z$. In particular,
$J_t$ is absolutely simple and $\rho_{\overline{\Q}}(J_t)=1$.
Each progression contains infinitely many geometrically nonisomorphic curves.
\end{theorem}

A'Campo, Bekki and Horawa \cite{ABH} give the integrality criterion and the
regulator formula used here. Our argument for Theorem~\ref{main}
starts with the matrix \eqref{matrix}. After rescaling the columns,
each of the three pairs of coalescing branch points contributes a
rank-one matrix. Their sum is nonsingular. Scholl's functoriality theorem
then rules out a second independent rational divisor class on $J_t$.
To control geometric endomorphisms in Theorem~\ref{geometric}, we
compare the reductions of $J_t$ at two primes.

For all sufficiently large positive integers $t$, Theorem~\ref{main}
gives $\dim_\Q\HM^3(M_t,\Q(2))_{\Z}\ge 2$.
It leaves open the exact rank, the lattice index and the comparison
with $L''(M_t,1)$ in \cite[Thm.~5.5]{ABH}. The asymptotic formula
gives no explicit threshold for $t$.

\section{Asymptotic analysis of the regulator matrix}
As $T\to+\infty$, two branch points approach $0$, two approach $1$
and the last two come together at infinity. To see this, rescale $f_T$
near each of the three points. At $0$ and $1$ we obtain, locally uniformly in $w$,
\begin{equation}\label{innerlimits}
 T f_T(w/T)\longrightarrow w(w-4),\qquad
 T f_T(1+w/T)\longrightarrow w(w+4).
\end{equation}
The rescaling at infinity gives $T^{-5}f_T(Tw)\to w^4(1+4w)$. By
Rouch\'e's theorem, each simple limiting root has exactly one nearby root
for large $T$. The pairs near $0$ and $1$, together with the root near
$-T/4$, account for all five finite roots, which are therefore distinct
and simple. Infinity is the sixth branch point. This proves nonsingularity
for large $T$. The singularities of \eqref{matrix}, including the
logarithmic weights at $0$ and $1$, are locally integrable. For fixed $T$
the integrands at infinity are $O(|z|^{-3}(1+\log|z|))$.

Set $L=\log T$ and
\[
 \vv_0=(1,0,0)^{\mathsf t},\qquad
 \vv_1=(1,2,1)^{\mathsf t},\qquad
 \vv_\infty=(0,0,1)^{\mathsf t}.
\]
The two logarithmic columns of $TR_T$ grow like $L^2$ and the
constant column grows like $L$. More precisely, we claim that
\begin{equation}\label{limit}
\begin{aligned}
 &T R_T\diag(L^{-2},L^{-2},L^{-1})\\
 &\qquad=\pi\bigl[-\vv_0+\vv_\infty,\ -\vv_1+\vv_\infty,\
              2(\vv_0+\vv_1+\vv_\infty)\bigr]+O(L^{-1}),
\end{aligned}
\end{equation}
where the error is entrywise.

\paragraph{Contributions from the annuli.}
Fix $0<\delta<1/4$ and $R>3$, and choose $M$ sufficiently large,
independently of $T$. For large $T$ the three annuli
defined by
\[
 \A_a:\ M/T\le |z-a|\le\delta\ \ (a=0,1),\qquad
 \A_\infty:\ R\le |z|\le T/M
\]
are disjoint. Factor $f_T(z)=Tz^2(z-1)^2(1+E)$, where
$E=4(z^3-z+1)/(Tz(z-1))$. On $\A_a$, writing $r=|z-a|$, we have
$E=O((Tr)^{-1})$ and $|E|\le1/2$ by the choice of $M$. Uniformly on
this annulus,
\begin{equation}\label{small}
 \frac{T\vv(z)}{|f_T(z)|}
 =r^{-2}\bigl(\vv_a+O(r+(Tr)^{-1})\bigr).
\end{equation}
Integration against the constant weight gives $2\pi L\vv_a+O(1)$,
whereas integration against $\log r$ gives $-\pi L^2\vv_a+O(L)$.
The logarithm associated with the other marked point is $O(r)$ and
contributes $O(1)$. These error bounds follow from
$\int_{M/T}^\delta(r+(Tr)^{-1})\ud r/r=O(1)$ and
$|\log r|=O(L)$ on the annulus.

On $\A_\infty$ put $r=|z|$. Here $E=O(r/T)$, $|E|\le1/2$
and
\[
 \frac{T\vv(z)}{|f_T(z)|}
 =r^{-2}\bigl(\vv_\infty+O(r^{-1}+r/T)\bigr).
\]
Both logarithms equal $\log r+O(1/r)$, so the contributions are
$\pi L^2\vv_\infty+O(L)$ for each logarithmic column and
$2\pi L\vv_\infty+O(1)$ for the constant column. The error follows by
integrating $r^{-1}+r/T$ against $\ud r/r$, with an additional factor
$O(L)$ for the logarithmic weights.

\paragraph{The remaining regions.}
On $|z-a|\le M/T$ write $w=T(z-a)$ and $g_{a,T}(w)=T f_T(a+w/T)$.
Then $T\ud A(z)/|f_T(z)|=\ud A(w)/|g_{a,T}(w)|$. Choose disjoint
disks around the two limiting roots in \eqref{innerlimits}. In each
disk, if $w_i(T)$ is the unique root of $g_{a,T}$, then
$|g_{a,T}(w)|\ge c|w-w_i(T)|$ with $c>0$ independent of $T$.
Indeed, we may take the disks small enough that the quotient by
$w-w_i(T)$ converges uniformly on each closed disk to a nonvanishing
function. On the rest of
$|w|\le M$ the denominator is bounded away from zero.
The root at $w=0$ is fixed, so $\int(1+|\log|w||)\ud A(w)/|w|$ there
is finite. The root near $\pm4$ stays away from $0$.
This region therefore contributes $O(1)$ to the constant column of
$T R_T$ and $O(L)$ to each logarithmic column, since the singular logarithm is
$\log|w|-L$ and $\vv(a+w/T)$ is bounded.

For $|z|\ge T/M$ set $z=Tw$ and $h_T(w)=T^{-5}f_T(Tw)$. Then
\[
 \frac{T\vv(z)}{|f_T(z)|}\ud A(z)
   =\frac{T^{-2}\vv(Tw)}{|h_T(w)|}\ud A(w).
\]
On $|w|\ge 1/M$ the only root is the simple root near $-1/4$.
The same reciprocal-distance estimate applies there. For large $|w|$
we have $|h_T(w)|\ge c|w|^5$ uniformly in $T$, since the leading
coefficient is $4$ and the other coefficients are uniformly bounded.
The numerator has norm at most $C(1+|w|^2)$, and each logarithm is
bounded in absolute value by $C+L+|\log|w||$. Integration gives
$O(1)$ for the constant column and $O(L)$ for each logarithmic column.

On the compact region $|z|\le R$, $|z|\ge\delta$, $|z-1|\ge\delta$,
the function $|f_T|/T$ is bounded away from zero for large $T$.
All three columns receive only $O(1)$ from this region.

Adding the contributions proves \eqref{limit}. After division by
$\pi$, the limiting matrix is
\[
 \begin{pmatrix}-1&-1&4\\0&-2&4\\1&0&4\end{pmatrix}.
\]
Its determinant is $12$. The determinant on the left of \eqref{limit}
is $T^3 L^{-5}\det R_T$, which gives \eqref{det}.

\section{Integral classes and the rational Picard number}
Fix an integer $t$ for which $C_t$ is nonsingular. Put $C=C_t$ and
$S=C^2$.

\paragraph{Integral representatives.}
With the normalisation of
\cite[(4.1.1), Lem.~4.6]{ABH}, the class $\alpha(P_a-O)$ is represented
by one half of the higher Chow cycle
\[
 (\Delta_C,x-a)-(\{P_a\}\times C,x-a)-(C\times\{O\},x-a),
\]
where on each curve $x-a$ is evaluated on its varying coordinate.
Multiplication of the function by a rational constant changes the cycle
by a decomposable class supported on the diagonal and coordinate fibres.
Its projection to $M_t$ is zero \cite[\S4.4]{ABH}.
A'Campo, Bekki and Horawa note the integrality of the projected
classes in \cite[\S1.9(2)]{ABH}. We spell out how their criterion
\cite[Thm.~4.15, Cor.~4.16]{ABH} applies here.
The integral model \eqref{curve} is smooth along $P_0,P_1,O$
in every residue characteristic. Along the affine sections the partial
derivative in $x$ is a unit. At infinity the substitution $u=1/x$, $v=y/x^3$ gives
\[
 v^2+u(1-u)v=u(1-u)(1+tu-(t+1)u^2+u^3),
\]
with unit partial derivative in $u$ at the origin. Each geometric special
fibre is irreducible. In odd characteristic the polynomial obtained by
completing the square has degree five. In characteristic two the
Artin--Schreier function
$(x^3+t x^2-(t+1)x+1)/(x(x-1))$ has a simple pole. Thus all three
sections lie in the smooth locus of the same component, and resolution
away from this locus preserves the same-component property. The
integrality criterion gives integral representatives modulo the stated
decomposable classes, hence integral classes after projection.

\paragraph{The regulator pairing.}
We identify the regulator pairings before making any assumption on
$\rho_\Q(J_t)$. Write $U=\bigwedge^2h^1(C)$ and consider the
space
\[
 W=H^{1,1}(U_\C)^{F_\infty=-1}.
\]
It has complex dimension three, with basis
$\delta_{11},\delta_{12},\delta_{22}$ in \cite[\S\S3.8, 3.11]{ABH}
attached to $dx/Y$ and $x\,dx/Y$. Here $F_\infty$ means the
complex-linear extension of topological complex conjugation on Betti
cohomology. Let $\lambda_\Delta$ denote integration over the diagonal on $W$. Its
kernel is
$H^{1,1}(M_{t,\C})^{F_\infty=-1}$, of dimension two. Indeed, the mixed diagonal
$p_1=\Delta_C-\{O\}\times C-C\times\{O\}$ has $p_1^2$ of degree $-4$,
and the projector defining $M_t$ is self-transpose \cite[\S3.5]{ABH}.

View the columns of $R_T$ as linear functionals on $W$ in this basis.
Up to nonzero factors, the third column is $\lambda_\Delta$ and the
first two restrict to the regulator pairings of $\xi_0$ and $\xi_1$
on $\ker\lambda_\Delta$. Indeed, a mixed
form vanishes on both coordinate fibres. On the diagonal the three
restrictions are respectively $2$, $4\operatorname{Re}x$, $2|x|^2$ times
$dx\wedge d\bar x/|Y|^2$. The regulator of a higher Chow symbol pairs by
integrating its logarithm against that form. Summing over the two sheets
gives \eqref{matrix} with a nonzero measure factor
\cite[\S\S3.16--3.17, Prop.~5.4]{ABH}. Changing the integral lift adds a
multiple of $\lambda_\Delta$, leaving its restriction to the kernel
unchanged.

Since $\ker\lambda_\Delta$ has codimension one, $\det R_T\ne0$ if
and only if the first two columns restrict to independent functionals
on this kernel. In particular, nonvanishing implies that the two
regulators are linearly independent in real Deligne cohomology.

\begin{lemma}\label{scholl}
If $t\in\Z$, $C_t$ is nonsingular and $\det R_T\ne0$, then
$\rho_\Q(J_t)=1$.
\end{lemma}
\begin{proof}
Suppose $\rho_\Q(J_t)>1$. Rational N\'eron--Severi classes inject into
Betti cohomology via the first Chern class on $\NS\otimes\Q$. Identify
$H^2(J_t)=\bigwedge^2 H^1(J_t)$
and $H^1(J_t)=H^1(C)$ by Abel--Jacobi. More explicitly, pullback along the
sum of the two Abel maps $C^2\to J_t$, followed by mixed K\"unneth
projection, sends $u\wedge v$ to $u\otimes v-v\otimes u$, an injection.
These operations are defined by algebraic correspondences over $\Q$.
The images of divisor classes have type $(1,1)$ and belong to the
untwisted $F_\infty=-1$ eigenspace, since their twisted classes in
$H^2(S,\Q(1))$ are invariant. The self-transpose projector $q$
defining $M_t$ removes a one-dimensional summand. Consequently there
is a rational divisor correspondence with nonzero projected class
$d\in\ker\lambda_\Delta$.

Intersection with this divisor followed by the trace defines a morphism
of rational Chow motives $M_t\to\Q(-1)$. Scholl's functoriality theorem
\cite[Thm.~1.1.6(i),(iii), preprint p.~4]{Scholl} sends each integral
$\xi_a$ into
\[
 \HM^3(\Q(-1),\Q(2))_{\Z}
 =\HM^1(\operatorname{Spec}\Q,\Q(1))_{\Z}
 =\Z^\times\otimes\Q=0.
\]
Here the last identity uses the regular model $\operatorname{Spec}\Z$.
Equivalently, the projective bundle formula on $\mathbb P^1_{\Z}$ gives
$K_1(\mathbb P^1_{\Z})\otimes\Q=0$, and $\Q(-1)$ is a summand of
$h(\mathbb P^1)$. Naturality of the real regulator with respect to
cycle products and proper trace implies that its pairing with $d$
vanishes for both $\xi_0$ and $\xi_1$. But the diagonal functional
also vanishes on $d$, contrary to the assumed nonvanishing of
$\det R_T$. The principal polarisation gives $\rho_\Q(J_t)\ge1$.
\end{proof}

\paragraph{Proof of Theorem~\ref{main}, concluded.}
By \eqref{det}, the determinant is nonzero for every sufficiently
large positive integer $t$. The regulator pairing and
Lemma~\ref{scholl} give the two assertions for these fibres.

For the generic fibre, spread the two higher Chow cycles and the
projector $q$ over a nonempty open subset of the parameter line on
which the family is smooth. A rational relation over $\Q(t)$
would hold after shrinking this open subset. Indeed, a chain exhibiting
the relation as a boundary in the higher Chow complex \cite{Bloch}
spreads to the family together with its finitely many faces. After further shrinking,
the supports in question are flat and have proper face intersections.
Specialisation to any remaining fibre preserves boundaries and commutes
with the relative correspondences. The same relation would therefore
hold on all such fibres, contradicting independence at sufficiently large
positive integer parameters. This proves independence in rational
motivic cohomology over $\Q(t)$.

\section{Geometric endomorphisms via good reduction}
Lemma~\ref{scholl} concerns divisors defined over $\Q$. To prove
Theorem~\ref{geometric} we bound the geometric endomorphism algebra
by specialising at two primes of good reduction.

\paragraph{Point counts.}
For each pair $(p,t\bmod p)$ in the table below, the discriminant
\[
 \operatorname{disc}_x(f_T)
   =256(T^4+8T^3-80T^2-384T-5888)
\]
is nonzero modulo $p$, so the reduction is smooth. Write
$N_i=\#C_t(\F_{p^i})$. The Frobenius polynomial is
\[
 P(X)=X^4-sX^3+bX^2-psX+p^2,
\]
where $s=p+1-N_1$ and $b=(s^2+N_2-p^2-1)/2$. For the last two
columns put $D=s^2-4(b-2p)$ and $N=(b+2p)^2-4ps^2$.
\begin{center}
\begin{tabular}{rrrrrr rr}
\toprule
$p$ & $t\bmod p$ & $N_1$ & $N_2$ & $s$ & $b$ & $D$ & $N$\\
\midrule
3  & 1 & 5  & 13  & $-1$ & 2 & 17 & 52\\
7  & 3 & 7  & 61  & $1$  & 6 & 33 & 372\\
11 & 3 & 15 & 117 & $-3$ & 2 & 89 & 180\\
\bottomrule
\end{tabular}
\end{center}
For each $x$ we count the square roots of $f_T(x)$ and add one
point at infinity to the sum over $x$. Over $\F_{p^2}$ we represent
elements as $u+v\sqrt d$ for a nonsquare $d$ modulo $p$.
The accompanying script \path{anc/verify_reductions.py} reproduces
the table and checks smoothness by computing $\gcd(f_T,f_T')$
modulo $p$. It also checks the field data used below, the two
congruence conditions and the determinant of the limiting matrix
after division by $\pi$.

\paragraph{The Frobenius fields.}
Let $\pi$ be a root of $P$ and set $\beta=\pi+p/\pi$.
Then $\beta^2-s\beta+b-2p=0$, so $F=\Q(\beta)=\Q(\sqrt D)$ is real
quadratic. In each row both conjugates of $\beta$ have absolute value
strictly less than $2\sqrt p$ (equivalently
$|s|+\sqrt D<4\sqrt p$). Consequently $\delta=\beta^2-4p$ is totally
negative, $W_p=F(\sqrt\delta)=\Q(\pi)$ is quartic and $P$ is irreducible.
Moreover, $F$ is its unique quadratic subfield. Otherwise $W_p$ would
be biquadratic, so $\delta=d_0u^2$ for some $d_0\in\Q^\times$ and
$u\in F^\times$, forcing $N_{F/\Q}(\delta)=N$ to be a rational square.
The tabulated norms rule this out.

\paragraph{Endomorphisms of the reductions.}
In each row $p\nmid b$, so the reduction of $P$ has a nonzero root
over $\overline{\F}_p$. Since all roots of $P$ are integral, at least
one is a $p$-adic unit. If $\Q(\pi^n)$ were proper for some $n>0$, it would be contained
in $F$ and $\pi^n$ would be real. Since complex conjugation sends
$\pi$ to $p/\pi$, this would give $\pi^{2n}=p^n$, impossible at a
$p$-adic embedding where $\pi$ is a unit. Thus every $\pi^n$ still has
degree four. On a four-dimensional rational $\ell$-adic Tate module
($\ell\ne p$) the Frobenius power consequently has four distinct
eigenvalues. Its centraliser is the four-dimensional algebra it
generates. Tate's theorem \cite{Tate} identifies the rational
endomorphisms over $\F_{p^n}$, after tensoring with $\Q_\ell$, with that
centraliser. The rational endomorphism algebra thus has dimension
four and already contains $W_p$, so it equals $W_p$.
All geometric endomorphisms are defined over finite extensions,
so the same holds over $\overline{\F}_p$.

\paragraph{Comparison at two primes.}
At a prime of good reduction, specialisation embeds the
characteristic-zero geometric endomorphism algebra into that of the
reduction. Indeed, after a finite extension over which an endomorphism
is defined, it extends to the abelian scheme. Specialisation preserves
its action on the prime-to-$p$ Tate module, which is faithful.
For $t\equiv3\bmod77$ we use the primes $7$ and $11$, whose
Frobenius fields have unique quadratic subfields $\Q(\sqrt{33})$
and $\Q(\sqrt{89})$, respectively. For $t\equiv10\bmod21$ we use
$3$ and $7$, which give $\Q(\sqrt{17})$ and $\Q(\sqrt{33})$.
In each pair the quadratic subfields are distinct. No number field strictly larger than $\Q$ can
embed into both. Thus $\End_{\overline{\Q}}(J_t)\otimes\Q=\Q$ and
$\End_{\overline{\Q}}(J_t)=\Z$. Poincar\'e reducibility gives absolute
simplicity, and the Rosati-invariant subspace of the endomorphism
algebra identifies with the rationalised geometric N\'eron--Severi
group, giving Picard number one.

\paragraph{Variation in each progression.}
In addition to $0$ and $1$, the branch set contains $u_T\sim4/T$ and
$v_T=1-4/T+o(1/T)$ by \eqref{innerlimits}. Their cross-ratio
$u_T(v_T-1)/(v_T(u_T-1))$ is nonzero and tends to zero. Each fixed
geometric genus-two isomorphism class has only finitely many cross-ratios
of ordered branch quadruples. Each progression therefore contains
infinitely many geometric isomorphism classes. This proves
Theorem~\ref{geometric}.

\pdfbookmark[1]{AI assistance}{ai}
\section*{AI assistance}
AI tools assisted in developing and checking the arguments, verifying
the finite computations and preparing the manuscript.

\end{document}